\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1.04in,vmargin=0.97in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdfauthor={C. M. Hong},pdfstartview=FitH}
\newtheorem{theorem}{Theorem}
\newcommand{\dd}{\mathrm d}
\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{28 December 2026.\quad\href{https://doi.org/10.5281/zenodo.25731738}{doi:10.5281/zenodo.25731738}}
\hypersetup{pdftitle={Oppenheimer and Volkoff's Stated Method Cannot Reproduce the Last Row of Table I}}
\title[Oppenheimer and Volkoff's Table I]{Oppenheimer and Volkoff's Stated Method Cannot Reproduce the Last Row of Table I}
\begin{document}
\begin{abstract}
We prove that Oppenheimer and Volkoff's stated method cannot reproduce
the last row of their 1939 Table~I. For infinite central density they
reported a dimensionless radius of $0.23$ and mass of $0.037$.
Interval integration gives $(0.230236,0.020350)$ with the plus sign
printed in equation~(19) and $(0.454109,0.045811)$ with the minus sign
required by their equation of state, to six decimal places.
Only the printed sign reproduces the radius. Neither sign reproduces
the mass. For the four finite central parameters, a Lean-verified bound
excludes every reported radius with the printed sign. With the corrected
sign the computed radii and masses agree with the table to within
$3.3\%$ and $1.8\%$, respectively.
\end{abstract}
\maketitle

\section{The calculation specified on page 378}
The last row of Table~I in \emph{On Massive Neutron Cores} \cite{OV}
has a special status. The first four integrations start at a regular centre.
For $t_0=\infty$ the authors describe a different calculation. They follow
their solution (22) of the \emph{approximate} core equations until the
Fermi parameter reaches $t=6$. They then use the full equations down to
the surface $t=0$. This prescription fixes both starting values,
\begin{equation}\label{switch}
 r_*=\sqrt{3/7}\,e^{-3},\qquad u_* = 3r_*/14.
\end{equation}
We denote the surface radius by $R$ and mass by $M=u(R)$, both in
the dimensionless units of their table. The following intervals enclose
the results of that precise switch. Section~3 describes the calculation.

\begin{center}\small
\begin{tabular}{@{}lcc@{}}
\toprule
Prescription & $R$ & $M$\\
\midrule
Table I, last row & $0.23$ & $0.037$\\
Printed $+$ & $[0.23023586048,0.23023586049]$ & $[0.02035041859,0.02035041860]$\\
Corrected $-$ & $[0.45410939080,0.45410939081]$ & $[0.04581074886,0.04581074887]$\\
\bottomrule
\end{tabular}
\end{center}

Rounding to the displayed precision allows a radius in $[0.225,0.235]$
and a mass in $[0.0365,0.0375]$. Only the plus radius lies in its interval.
The minus radius is between $1.97$ and $1.98$ times the published value.
Neither mass can round to $0.037$. The result concerns the stated algorithm.
Its output need not equal the limit of the regular sequence as
$t_0\to\infty$, since the core approximation is cut off at a fixed $t$.

The value has continued to circulate. Bisnovatyi-Kogan \cite[Table~1]{BK}
reproduces the corresponding $0.34$ solar masses and $3.1$~km.
The radius agreement alone cannot identify the authors' actual computation.

\newpage
\section{The sign and a uniform radius bound}
Put
\[
 D(t)=\sinh t-t,\qquad B_\pm(t)=\sinh t\pm8\sinh(t/2)+3t .
\]
Equations (11) and (12) of \cite[p.~377]{OV} give $\rho=KD$ and $p=KB_-/3$.
In (17) the pressure term is $(4\pi K/3)r^3B_-$. Setting $4\pi K=1$
leaves the minus sign in place, as in \cite[Q.~4a]{Ox}. Equation (19)
prints a plus sign. For $t>0$ the common prefactor reduces by double angles,
\[
 \frac{\sinh t-2\sinh(t/2)}{\cosh t-4\cosh(t/2)+3}=\coth(t/4).
\]
Thus the two systems to compare are
\begin{equation}\label{eq}
 u'=r^2D(t),\qquad
 t'=-4\coth(t/4)\frac{u+r^3B_\pm(t)/3}{r(r-2u)} .
\end{equation}
The discrepancy is most pronounced near the surface. Since
$B_-'(t)=8\sinh^4(t/4)$ and $B_+'(0)=8$, we have
$B_-(t)/t^5\to1/160$ and $B_+(t)/t\to8$.

\begin{theorem}
Suppose the plus system holds on $0<r<R$, with $0\le2u<r$,
$t>0$ there and $t(R)=0$ by continuity. Then
\[
 R^2\le\frac{25}{128}.
\]
If $t(0+)=t_0<\infty$, then also $R^2\le3t_0/64$.
\end{theorem}
\begin{proof}
Let $x=t/4$, $s=\sinh x$, $c=\cosh x$, $z=s/c$, and set
\[
 W(t)=\frac{3z}{16}+\frac{z^3}{128}.
\]
The key estimate is $(8c^2+s^2)B_+(4x)\ge256sc^3$.
Indeed, multiply the difference by $c$ and use $c^2=1+s^2$ to obtain
\[
 60s^5+72s^7+12(8c^2+s^2)(xc-s)\ge0,
\]
since $(x\cosh x-\sinh x)'=x\sinh x\ge0$. Consequently
$W'(t)\coth(t/4)B_+(t)\ge3/2$.
Dropping $u$ from the numerator and replacing $r-2u$ by $r$ in
\eqref{eq} gives
\[
 -\frac{\dd}{\dd r}W(t(r))\ge 2r .
\]
Hence $R^2-a^2\le W(t(a))\le25/128$ for every $0<a<R$.
Let $a\downarrow0$. No value of $t$ at the centre is required.

For the second bound, $B_+(t)\ge8t$ and $\coth(t/4)\ge4/t$
give $-t'\ge128r/3$. Apply the same argument to $3t/64$.
\end{proof}
In particular $R<0.442$ even for a singular centre of the full plus
system. The switched calculation begins at $r_*$, so the direct estimate
there is $R^2\le r_*^2+25/128$. For $t_0=1,2,3,4$ the second bound gives
$R<0.434$ in every case. The smallest tabulated finite-row radius is
$0.50$. Allowing $0.005$ for rounding leaves all four contradictions intact.
\newpage
\section{Enclosing the last row}
A direct integration in $r$ meets a pole in $\coth(t/4)$ at the surface.
Instead set $s=6-t$, $X=e^{t/2}$, and use a dot for $\dd/\dd s$.
With $D$ and $B$ evaluated at $6-s$, equations \eqref{eq} become
\begin{equation}\label{inverse}
 \dot r=\frac{X-1}{X+1}\frac{r(r-2u)}{4(u+r^3B/3)},\qquad
 \dot u=r^2D\dot r,\qquad \dot X=-X/2 .
\end{equation}
Here $D=(X^2-X^{-2})/2-t$ and $B=D+4t\pm4(X-X^{-1})$.
The system is rational and the surface is the fixed endpoint $s=6$.
Both brackets are positive for $t>0$. The checked inequalities $u>0$
and $r>2u$ imply that $r$ increases up to the surface, so inversion
recovers the physical branch for $t>0$.

\subhead{Interval calculation}
The companion program \texttt{Enclose.py} uses integer endpoints scaled by
$2^{144}$, rounding each arithmetic operation outwards. It brackets
$\sqrt{3/7}$ by integer square root and $e^3$ by the exponential series
through degree 70 with one extra last term as a tail bound.
Indeed, successive term ratios beyond that point are below $1/2$.
This encloses \eqref{switch} and $X(0)=e^3$.

Write $Y=(r,u,X)$ and $\dot Y=f(s,Y)$. Divide $[0,6]$ into 512 steps
of length $h=6/512$. At each step, starting from an interval box $Y_i$,
the program finds a larger box $Z$ satisfying
\[
 Y_i+[0,h]f([s_i,s_i+h],Z)\subset\operatorname{int}Z .
\]
All divisors have positive lower bounds on the box, and $r>2u>0$
holds there. Smoothness gives local existence and uniqueness. A first
exit would contradict the inclusion by integration, so continuation
covers the step. The search for $Z$ is heuristic. The inclusion itself
is checked by interval arithmetic.

\subhead{Taylor step}
Let $C_k$ denote the $k$th derivative divided by $k!$ along a solution.
Ordinary series multiplication and division in \eqref{inverse} give
$C_{k+1}$ by dividing the coefficient of degree $k$ in $f$ by $k+1$.
The next box is computed in Horner form from
\[
 \sum_{k=0}^{9} h^k C_k(s_i,Y_i)
       +h^{10} C_{10}([s_i,s_i+h],Z).
\]
The final term encloses the componentwise Taylor remainders.
All steps pass for both signs. The resulting enclosures on page~1 refer
only to the switch at six. They exclude the reported mass even if the
printed radius is accepted exactly as given. A second run with 768 steps
and a degree-12 remainder in \texttt{Refine.py} gives narrower intervals
inside all four displayed bounds.

\subhead{Independent check}
We also integrate in $r$ with $H=\log\cosh(t/4)$. Then
$H'=-(u+r^3B/3)/(r(r-2u))$ and
$t=4\operatorname{arsinh}\sqrt{e^{2H}-1}$. The first zero of $H$
marks the surface. This calculation agrees with the intervals to six
decimal places for both entries and both signs.

\newpage
\section{The four regular centres and the limiting sequence}
For finite $t_0$ write $H_0=\log\cosh(t_0/4)$. Applying l'H\^opital's
rule first to $u/r^3$ and then to $(H-H_0)/r^2$ gives
\[
 \frac{u}{r^3}\longrightarrow\frac{D(t_0)}3,\qquad
 \frac{H-H_0}{r^2}\longrightarrow-\frac{D(t_0)+B_\pm(t_0)}6 .
\]
Using these leading terms to start the radial integration gives the
following comparison. All entries after the historical pair are numerical
estimates, with $R$ preceding $M$.
\begin{center}\small
\begin{tabular}{@{}crr@{\quad}rr@{\quad}rr@{}}
\toprule
 &\multicolumn{2}{c}{Table I of \cite{OV}}&\multicolumn{2}{c}{Printed $+$}&\multicolumn{2}{c}{Corrected $-$}\\
$t_0$ & $R$ & $M$ & $R$ & $M$ & $R$ & $M$\\
\midrule
1&1.55&0.033&0.211129&0.000081&1.516382&0.032460\\
2&0.98&0.066&0.277996&0.001519&0.959019&0.065890\\
3&0.70&0.078&0.301741&0.006724&0.677168&0.076639\\
4&0.50&0.070&0.294666&0.014978&0.509142&0.071065\\
\bottomrule
\end{tabular}
\end{center}
The largest relative differences for the minus sign occur at $t_0=3$,
about $3.26\%$ for radius and $1.74\%$ for mass. Several discrepancies
exceed rounding alone. Page~378 specifies no step size or surface
interpolation rule from which to reconstruct a historical error budget.

\subhead{Moving the switch}
Using $t=T$ in (22) gives $r_*=\sqrt{3/7}\,e^{-T/2}$.
For $T=12,20,28$ the corrected pairs agree to five decimals at
$(0.45186,0.04588)$. Starting at a regular centre with $t_0=36$
gives the same rounded pair. The difference from the $T=6$ calculation
illustrates the effect of using the approximate core at a finite cutoff.

\subhead{Multiplicity}
The authors describe two equilibria over an intermediate mass range
\cite[p.~378]{OV}. At $t_0=1,3,8,11,14$ the corrected masses are
$0.03246,0.07664,0.03970,0.04753,0.04570$. They alternate about $0.046$,
suggesting at least four crossings. The spiral is known. Makino \cite{Ma}
proves a spiral theorem under assumptions on the equation of state, and
Sagert et al.\ \cite[Fig.~10]{Sa} plot the ideal neutron gas. Our samples
give numerical evidence only. Counting equilibria says nothing by itself
about how many are stable.

\subhead{Verification}
The accompanying archive contains \texttt{Audit.lean} and the proof sources
for Lean~4.37.1. Lean checks both radius bounds, the sign and variable
changes, the centre limits and the comparisons given the interval endpoints.
The interval integration is a separate integer computation.
\texttt{Reconstruct.py} supplies the floating-point checks.
The SHA-256 of \texttt{SOURCE.sha256} begins \texttt{1f6567ea024fc1fc}.

\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\end{document}